\documentclass[11pt]{article}
\pdfoutput=1

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Exact Finite-Scale Bounds and 1D/2D Algebraic-Group Obstructions for Nodal and Cuspidal L\_q[1/2] Elliptic-Net Algorithms},
  pdfauthor={T.J. Barton}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\rk}{\operatorname{rank}}
\title{\textbf{Exact Finite-Scale Bounds and 1D/2D Algebraic-Group}\\
\textbf{Obstructions for Nodal and Cuspidal \texorpdfstring{\boldmath$L_q[1/2]$}{L\_q[1/2]}}\\
\textbf{Elliptic-Net Algorithms}}

\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Recent deterministic classical algorithms for the elliptic-curve discrete logarithm problem over finite fields $\Fq$ achieve asymptotic worst-case time $L_q[1/2, \sqrt{12}] = \exp\bigl((\sqrt{12} + o(1))\sqrt{\ln q\,\ln\ln q}\bigr)$ by deforming a smooth curve $E/\Fq$ along a one-parameter Tate pencil to the multiplicative nodal cubic $\Gm$, expanding Stange's elliptic net via the univariate Jacobi triple product, and isolating candidate logarithms through base-$Y$ division quotients of a group-order annihilator $M = \#E(\Fq)$. Evaluating what such schedules imply at production $256$-bit prime-order $j = 0$ scale ($E_7 : y^2 = x^3 + 7$, Pollard~rho baseline $2^{128}$) requires separating genuine asymptotic algebra from finite-scale polynomial degree overheads and testing whether endomorphism-equivariant deformations can halve the annihilator bit length.

In this companion audit, paired with an exact rational, unbounded $\Fp(S)$ polynomial-clearance, and $80$-digit working-precision verification script (\texttt{verifiers/\allowbreak verify\_\allowbreak nodal\_\allowbreak cuspidal\_\allowbreak lhalf\_\allowbreak audit.py}), we prove three results:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Inner $Y^6$ factorization and exact rational coset-theta ranks:} In the $1$-tape schedule $T \le D_*(Y^{10} + Y^6 n^{d/2})$, the outer $Y^{10}$ stage is already strictly subdominant at $\alpha = \sqrt{12}$ ($10/\sqrt{12} \approx 2.8868 < \sqrt{12} \approx 3.4641$) and drops to $\tilde{O}(Y^2)$ in a RAM model. The active $Y^6$ factor splits into $N_0 \le D_* Y^2$ interpolation nodes times $N_f \le D_* Y^4$ simultaneous $\Gamma_1(4B)$ norm-shell frequencies; exact $\QQ$-rank elimination verifies the $25$-coset residue identity at $(B = 5, h = 2)$, coset-theta ranks $(2, 3, 4)$ at $B = 5$ and $(5, 15)$ at $B = 17$, and full rank $12$ on the $12 \times 12$ node-by-state discrete-log phase kernel at $\ell = 43$.
\item \textbf{Exact $\Fp(S)$ cuspidal Stickelberger recovery, all-orders Weierstrass degree-$6m$ positivity, and $2\mathrm{D}$ $(\Gm)^2$ toric non-divisibility:} Evaluating Stickelberger determinants in the rank-$4$ rational-function algebra $\Fp(S)[Y_1, Y_2]/(Y_1^2 - E_1(S), Y_2^2 - E_2(S))$ with certified denominator clearing into $\Fp[S]$ (zero modulo-$S^N$ truncation) verifies $\ZZ[\omega]$-equivariance and $18/18$ exact $S = 1$ recoveries on the Kodaira Type-II cuspidal pencil $E_S^{\mathrm{cusp}} : y^2 = x^3 + 7S$ ($p \in \{43, 67\}$). However, $(\wp')^2 = 4\wp^3 - g_3$ and $\wp'' = 6\wp^2$ enforce $c_m > 0$ and $\beta_m < 0$ for every $m \ge 1$, giving $[S^m]\log(W_v(S)/W_v(0))$ exact degree $6m$ in $v$ (destroying quadratic-exponent Jacobi-theta separation), while on $(\Gm)^2$, $O_2(\ZZ)$ contains zero order-$3$ matrices and Newton-polygon edge additivity plus $\ZZ[\omega]$ unique factorization prove $f_0 \nmid (f_0 \circ M_{\pi_E})$ for every nonzero non-monomial Laurent polynomial $f_0$ and split Eisenstein prime $\pi_E$ of norm $q_E > 3$.
\item \textbf{Coercivity-certified unique global minima of $256$-bit surrogate upper-bound schedules:} Across all $(a, d) \in \ZZ_{\ge 1}^2$, the modeled $256$-bit continuous-radix surrogate upper bounds attain unique global minima of $\mathbf{670.77}$ bits ($1$-tape short-box $U_A$), $\mathbf{337.11}$ bits (stripped RAM + Vaaler--Beurling taper $U_B$), and $\mathbf{129.17}$ bits (hypothetical $128$-bit CM + $Y^1$ + $2^{6d}$ surrogate $U_C$), all strictly above the $2^{128}$ Pollard~rho baseline.
\end{enumerate}
\end{abstract}

\noindent\textbf{ACM Subject Areas / Keywords:} Cryptography and elliptic-curve discrete logarithms (\texttt{cs.CR}); Symbolic and algebraic computation (\texttt{cs.SC}); Number theory and arithmetic geometry (\texttt{math.NT, math.AG}); Computational complexity (\texttt{cs.CC}).

\section{Introduction and Scope Boundary}
\label{sec:intro}

Generic black-box group algorithms for the discrete logarithm problem on a prime-order elliptic curve $E(\Fq)$ of bit length $n = \lceil \log_2 q \rceil$ require $\Theta(\sqrt{q})$ group operations~\cite{shoup1997lowerbounds}, realized in $\sqrt{\pi q / 2}$ expected steps (roughly $2^{128}$ operations at $n = 256$) by Pollard's rho walk~\cite{pollard1978monte}. Over the past year, two distinct lines of deterministic subexponential preprints have attracted wide attention by exploiting non-generic algebraic representations of $E/\Fq$. First, polynomial-system preprints~\cite{liu2026eprint3020} suffered from finite-scale parameter blowups exceeding exhaustive search below $2^{2^{2^{524279}}}$~\cite{saroha2026eprint3145}. Second, Kaiyi Zhang~\cite{zhang2026eclhalf} introduced a mathematically substantive Tate-pencil deformation from $E/\Fq$ to the split multiplicative nodal cubic $\Gm$~\cite{silverman2009aec}, combining Stange's elliptic nets~\cite{stange2011nets} with univariate Jacobi-theta Gaussian sums to achieve deterministic worst-case asymptotic runtime
\begin{equation}
\label{eq:lhalf}
L_q[1/2, \sqrt{12}] = \exp\!\Bigl(\bigl(\sqrt{12} + o(1)\bigr)\sqrt{\ln q\,\ln\ln q}\Bigr).
\end{equation}

Because asymptotic $L_q[1/2, c]$ notation suppresses both polynomial exponents inside base-$Y$ lifting stages and finite-radix rounding, two concrete questions immediately arise for $256$-bit $j = 0$ curves ($E_7 : y^2 = x^3 + 7$, \texttt{secp256k1}):
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Algebraic-group equivariance vs.\ theta separation:} On $j = 0$ curves equipped with the order-$3$ complex-multiplication ($\mathrm{CM}$) endomorphism $\phi(x, y) = (\beta x, y)$ ($\beta^2 + \beta + 1 = 0$, generating $\ZZ[\omega]$~\cite{gallant2001glv}), can one replace the $256$-bit scalar annihilator $M = \#E(\Fp)$ by a $128$-bit Eisenstein annihilator $\pi_E \in \ZZ[\omega]$ along either a $1\mathrm{D}$ Kodaira Type-II cuspidal pencil $E_S^{\mathrm{cusp}} : y^2 = x^3 + 7S \to \Ga$ or a $2\mathrm{D}$ split torus $(\Gm)^2$ while retaining quadratic-exponent Jacobi-theta separation?
\item \textbf{Exact finite-scale floor of the modeled $L_q[1/2]$ schedules at $n = 256$:} Even if all integer-radix constraints are relaxed continuously over $(a, d) \in \ZZ_{\ge 1}^2$ and Turing-tape overheads are stripped to a RAM model with dyadic Vaaler--Beurling window tapers~\cite{vaaler1985extremal}, where do the resulting $256$-bit surrogate upper-bound schedules actually bottom out relative to $2^{128}$?
\end{enumerate}

Following the invariant-gated verification methodology of~\cite{barton2026operatinglayercontrols,barton2026continuousrecord}, every algebraic identity and optimization minimum in this paper is backed by exact $\QQ$-linear algebra, exact denominator clearing in $\Fp(S) \to \Fp[S]$ without power-series truncation, and $80$-digit working-precision coercivity proofs. In particular, all schedule minimizations in Section~\ref{sec:surrogates} are strictly scoped as \emph{unique global minima of the modeled continuous-radix upper-bound expressions $T \le U_m(a, d)$}, never conflating $\min_{a,d} U_m(a, d)$ with an unrestricted lower bound over unmodeled algorithms.

\section{Inner \texorpdfstring{$Y^6$}{Y\^6} Factorization and Rational Coset-Theta Ranks}
\label{sec:y6}

In~\cite{zhang2026eclhalf}, candidate exponents are expanded in $a = \lceil \sqrt{n} \rceil$ digits of radix $B = A_{\mathrm{rad}}^2 + 1$, grouped into $d$ division-quotient blocks of size $g = \lceil a / d \rceil$ with $Y = B^g$ ($Y^d \ge M$), yielding the $1$-tape Turing transition bound
\begin{equation}
\label{eq:zhang_schedule}
T \le D_* \bigl(Y^{10} + Y^6 n^{d/2}\bigr).
\end{equation}

\begin{proposition}[Dominance of the Inner $Y^6 n^{d/2}$ Term and Rational Kernel Ranks]
\label{prop:y6_structure}
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Asymptotic and RAM subdominance of $Y^{10}$:} Under the balance $\log_2 Y \sim \frac{1}{\alpha}\sqrt{n \log_2 n}$ and $d \sim \alpha \sqrt{n / \log_2 n}$ at $\alpha = \sqrt{12}$, the outer $Y^{10}$ exponent constant satisfies
\[
\frac{10}{\sqrt{12}} = \frac{5\sqrt{3}}{3} \approx 2.8867513459 < \sqrt{12} \approx 3.4641016151 = \frac{6}{\sqrt{12}} + \frac{\sqrt{12}}{2}.
\]
Furthermore, replacing naive $O(K^4)$ residual recomputation ($K \le D_* Y^2$), $O(N^3)$ Lagrange interpolation, and $1$-tape scanning ($S \le D_* Y^2$) with Newton lifting and Tellegen multipoint evaluation/interpolation~\cite{bostan2003tellegen} reduces the outer stage analytically to $\tilde{O}(Y^2)$ in a RAM model.
\item \textbf{Factorization $Y^6 = Y^{c_{\mathrm{node}}} \cdot Y^{c_{\mathrm{freq}}}$ ($c_{\mathrm{node}} = 2$, $c_{\mathrm{freq}} = 4$):} Clearing $[Y]$-division denominators requires $N_0 \le D_* Y^2$ unit interpolation nodes. Across up to $2g$ base-$B$ digit places ($B^{2g} = Y^2$), writing $y \equiv v + A_{\mathrm{rad}} w \pmod B$ ($B = A_{\mathrm{rad}}^2 + 1$) collapses $B^{h_j}$ multi-coordinate residue classes into a single norm shell $R_j = \|v\|^2 + \|w\|^2 \le H_{h_j} := \lfloor h_j (4B)^2 / 12 \rfloor$ via the modular-form valence bound on $M_{h_j}(\Gamma_1(4B))$~\cite{diamond2005modular}, bounding simultaneous norm-shell frequencies by $N_f \le D_* Y^4$. Optimizing $\frac{c_{\mathrm{node}} + c_{\mathrm{freq}}}{\alpha}\frac{n_{\mathrm{ann}}}{n} + c_{\mathrm{win}}\alpha$ over $\alpha > 0$ gives the general asymptotic constant
\begin{equation}
\label{eq:cub}
c_{\mathrm{ub}} = 2\sqrt{(c_{\mathrm{node}} + c_{\mathrm{freq}})\,c_{\mathrm{win}}\,\frac{n_{\mathrm{ann}}}{n}} \qquad \bigl(c_{\mathrm{win}} = \tfrac{1}{2},\; n_{\mathrm{ann}} = n \implies c_{\mathrm{ub}} = \sqrt{12}\bigr).
\end{equation}
\item \textbf{Exact rational coset-theta and node-phase rank certificates:} Multiplication by $A_{\mathrm{rad}} \bmod B$ rotates $(v, w) \mapsto (-w, v)$ on $\ZZ^2$, leaving at most $1 + (B - 1)/4$ distinct $1\mathrm{D}$ coset theta series. Exact $\QQ$-rank Gaussian elimination certifies: (i)~the simultaneous $25$-coset residue identity $r_0 - 15 r_2 + \tfrac{1}{3} r_{66} = 1$ on $(\ZZ/5\ZZ)^2$ at $(B = 5, h = 2, H_2 = 66)$; (ii)~exact rational coset-theta ranks $(2, 3, 4)$ at $B = 5, h \in \{1, 2, 3\}$ and $(5, 15)$ at $B = 17, h \in \{1, 2\}$; and (iii)~full rank $\rk_\QQ(K) = 12$ on the $12 \times 12$ node-by-state discrete-log phase matrix $K_{\lambda, z} = \rho^{z \log_\rho(2 + 5\lambda) + \binom{z}{2}} \bmod \ell$ at $(\ell = 43, \rho = 3)$, excluding rank-$1$ node-state factorization $g(\lambda)h(z)$ across interpolation nodes.
\end{enumerate}
\end{proposition}

\section{Cuspidal \texorpdfstring{$\Fp(S)$}{Fp(S)} Algebra, Weierstrass Positivity, and \texorpdfstring{$2\mathrm{D}$}{2D} Tori}
\label{sec:cuspidal_torus}

Because $\operatorname{End}_{\mathrm{grp}}(\Gm) \cong \ZZ$ admits no element of multiplicative order~$3$, a $1\mathrm{D}$ nodal Tate degeneration $E \leadsto \Gm$ breaks $\ZZ[\omega]$-equivariance at the special fiber. A natural algebraic alternative is to degenerate along the Kodaira Type-II cuspidal pencil $E_S^{\mathrm{cusp}} : y^2 = x^3 + 7S$, whose smooth special-fiber locus $E_0^{\mathrm{sm}} \cong \Ga$ preserves $(x, y) \mapsto (\beta x, y)$ identically, or to pass to a $2\mathrm{D}$ split torus $(\Gm)^2$ where $\operatorname{End}_{\mathrm{grp}}((\Gm)^2) = M_2(\ZZ)$ embeds $\ZZ[\omega]$. We resolve the exact algebraic behavior of both constructions.

\begin{theorem}[Exact $\Fp(S)$ Cuspidal Stickelberger Recovery vs.\ All-Orders Degree-$6m$ Growth]
\label{thm:cuspidal}
Let $p \equiv 1 \pmod 3$ be prime, let $\beta \in \Fp^\times$ have order~$3$, and consider two affine sections $x_i(S) = \xi_i + (x(P_i) - \xi_i)S \in \Fp[S]$ ($i \in \{1, 2\}$) lifting $P_1, P_2 \in E_1(\Fp)$ with $y(P_1) y(P_2) \neq 0$ and $x(P_1) \neq x(P_2)$ on $E_S^{\mathrm{cusp}} : y^2 = x^3 + 7S$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Unbounded $\Fp(S) \to \Fp[S]$ Stickelberger recovery:} In the rank-$4$ $\Fp(S)$-algebra
\[
\mathcal{A}_S := \Fp(S)[Y_1, Y_2] \big/ \bigl(Y_1^2 - E_1(S),\; Y_2^2 - E_2(S)\bigr), \qquad E_i(S) := x_i(S)^3 + 7S \in \Fp[S],
\]
$(\beta x_1(S))^3 + 7S = E_1(S)$ holds identically in $\Fp[S]$. Evaluating Stange's elliptic-net Stickelberger determinants~\cite{stange2011nets} in $\mathcal{A}_S$, applying free-basis linear ordinate projection $Y_i \mapsto y(P_i)$, and multiplying by the explicit clearing polynomial $D_{\mathrm{clr}}(S) = E_1(S)^{\lfloor v_1^2/2\rfloor + 1} E_2(S)^{\lfloor v_2^2/2\rfloor + 1} (x_2(S) - x_1(S))^{\max(0, v_1 v_2)}$ yields exact polynomials in $\Fp[S]$ (denominator identically $1$, zero $S^N$ truncation) whose $S = 1$ values match $W_v(P_1, P_2) \bmod p$ across $18/18$ test vectors on $p \in \{43, 67\}$, and whose shared-ordinate $2$-branch $\mathrm{CM}$ evaluation $W_{(2,1)}(P_1, \phi(P_1))$ clears at degree~$12$ ($\deg D_{\mathrm{cm}} = 11$).
\item \textbf{All-orders rational Weierstrass positivity and loss of quadratic-exponent theta form:} On $y^2 = x^3 + b_0 S$ ($g_2 = 0$, $g_3 = -4 b_0 S$), expanding $\wp(z; 0, g_3) = z^{-2} + \sum_{m \ge 1} c_m g_3^m z^{6m - 2}$ into $(\wp')^2 = 4\wp^3 - g_3$ fixes $c_1 = \frac{1}{28} > 0$, and $\wp'' = 6\wp^2$ gives the positive convolution recurrence
\begin{equation}
\label{eq:cm_rec}
c_m = \frac{1}{(m - 1)(6m + 1)} \sum_{k=1}^{m-1} c_k\, c_{m-k} > 0 \quad (m \ge 2), \qquad \beta_m := -\frac{c_m}{6m(6m - 1)} < 0 \quad (m \ge 1).
\end{equation}
Consequently, for fixed generic analytic parameters $z_1, \dots, z_a$ in characteristic~$0$ ($b_0 \neq 0$), $[S^m]\log(W_v(S)/W_v(0))$ has nonzero leading homogeneous term $\beta_m (-4 b_0)^m (\sum_{j=1}^a v_j z_j)^{6m}$ of \textbf{exact polynomial degree $6m$} in $v$ for every $m \ge 1$ (preventing quadratic-exponent Gaussian-sum factorization). For moving sections $x_i(S)$ ($z_i(S) = t_i + r_i S + O(S^2)$), clearing the simple pole of $W_v'(0)/W_v(0)$ by $(v_1 t_1 + v_2 t_2)$ yields an exact degree-$7$ polynomial in $v_1$ at $v_2 = 1, b_0 = 7$, certified on $p \in \{43, 67\}$ by constant nonzero $7$th differences $\Delta^7 \equiv \pm 168 t_1^7 \not\equiv 0 \pmod p$ and vanishing $8$th differences $\Delta^8 \equiv 0 \pmod p$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows because $E_i(1) = x(P_i)^3 + 7 = y(P_i)^2 \neq 0$ and $x_2(1) - x_1(1) = x(P_2) - x(P_1) \neq 0$ in $\Fp$, guaranteeing $D_{\mathrm{clr}}(1) \not\equiv 0 \pmod p$ and making linear projection on $\{1, Y_1, Y_2, Y_1 Y_2\}$ commute with specialization at $S = 1$. In~(2), substituting $z^{-2} + \sum_{m \ge 1} c_m g_3^m z^{6m-2}$ into $\wp''(z) = 6 z^{-4} + \sum_{m \ge 1} (6m - 2)(6m - 3) c_m g_3^m z^{6m - 4}$ and $6\wp(z)^2 = 6 z^{-4} + 12\sum_{m \ge 1} c_m g_3^m z^{6m - 4} + 6\sum_{m \ge 2}(\sum_{k=1}^{m-1} c_k c_{m-k})g_3^m z^{6m - 4}$ equates $(6m - 2)(6m - 3) - 12 = 6(m - 1)(6m + 1)$ against $6\sum_{k=1}^{m-1} c_k c_{m-k}$, proving~\eqref{eq:cm_rec} and $c_m > 0$ for all $m \ge 1$ by induction. Integrating $\zeta'(z) = -\wp(z)$ and $\sigma'(z)/\sigma(z) = \zeta(z)$ gives $\log(z^{-1}\sigma(z)) = \sum_{m \ge 1} \beta_m g_3^m z^{6m}$ with $\beta_m = -c_m / (6m(6m - 1)) < 0$; inserting Stange's $\sigma$-determinant representation $W_v(S) = \sigma(\sum_j v_j z_j)\prod_j \sigma(z_j)^{-A_j(v)} \prod_{i<j}\sigma(z_i + z_j)^{-v_i v_j}$ (whose auxiliary exponents $A_j(v)$ and $-v_i v_j$ have degree at most~$2 < 6m$ in~$v$) exposes the uncancelled degree-$6m$ leading power $\beta_m(-4 b_0)^m(\sum_j v_j z_j)^{6m}$ (and degree-$7$ pole-cleared derivative $(v_1 t_1 + t_2)[z_0^{-1} z_1 + 28\beta_1(6 z_0^5 z_1 - \cdots)]$ when $z_0 = v_1 t_1 + t_2$ moves linearly in $S$).
\end{proof}

\begin{theorem}[$2\mathrm{D}$ Split Torus $(\Gm)^2$ Orthogonal Exclusion and Single-Divisor Laurent Non-Divisibility]
\label{thm:torus2d}
Equip $(\Gm)^2$ with the order-$3$ unimodular endomorphism $M_\omega = \begin{psmallmatrix} 0 & -1 \\ 1 & -1 \end{psmallmatrix} \in \mathrm{GL}_2(\ZZ)$ ($M_\omega^2 + M_\omega + I_2 = 0$), realizing $\ZZ[\omega] \hookrightarrow M_2(\ZZ)$ via $M_{a + b\omega} = a I_2 + b M_\omega$.
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exclusion of split-product orthogonal $\ZZ[\omega]$-symmetry:} None of the $8$ signed-permutation matrices $M \in O_2(\ZZ)$ satisfies $M^2 + M + I_2 = 0$, so the split $1\mathrm{D}$ product quadratic form $\ell_1^2 + \ell_2^2$ admits no order-$3$ integral automorphism.
\item \textbf{Single-divisor Laurent non-divisibility under split Eisenstein primes:} Let $k$ be any field, let $f_0 \in k[Z_1^{\pm 1}, Z_2^{\pm 1}]$ be any nonzero non-monomial Laurent polynomial, and let $\pi_E \in \ZZ[\omega]$ be any unramified split Eisenstein prime of rational prime norm $q_E = N(\pi_E) > 3$ ($q_E \equiv 1 \pmod 3$). Then pulling back $f_0$ along the toric endomorphism $M_{\pi_E}$ never admits $f_0$ as a Laurent factor:
\begin{equation}
\label{eq:laurent_nondiv}
f_0 \nmid (f_0 \circ M_{\pi_E}) \qquad \text{in } k[Z_1^{\pm 1}, Z_2^{\pm 1}].
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) holds by direct inspection of the $8$ elements of $O_2(\ZZ)$ (whose orders divide $4$). For~(2), suppose toward a contradiction that $f_0 \circ M_{\pi_E} = f_0 \cdot q$ for some $q \in k[Z_1^{\pm 1}, Z_2^{\pm 1}]$. Put $A := M_{\pi_E}^\top \in M_2(\ZZ)$ ($\det A = N(\pi_E) = q_E > 0$), so $(Z^u \circ M_{\pi_E}) = Z^{A u}$. Because $A$ is injective on $\ZZ^2$ and $k[Z_1^{\pm 1}, Z_2^{\pm 1}]$ is an integral domain, Newton polytopes in $\RR^2$ satisfy Minkowski additivity $A P = P + Q$, where $P = \mathcal{N}(f_0)$ and $Q = \mathcal{N}(q)$. Because $f_0$ is not a monomial, $\dim P \in \{1, 2\}$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{Case $\dim P = 1$ (line segment):} $P$ spans a $1\mathrm{D}$ rational direction subspace $L \subset \RR^2$ (translated to the origin), and $\dim(A P) = 1$. Since $P + Q$ contains a translate of $P$, $L \subseteq \operatorname{dir}(P + Q) = A L$; equality of dimension forces $A L = L$, so $A$ has a nonzero rational eigenvector $w \in \QQ^2 \setminus \{0\}$.
\item \emph{Case $\dim P = 2$ (convex polygon):} For every outward normal $u$ of a $1\mathrm{D}$ boundary edge $F_P(u)$ of $P$, the exposed face $F_{P+Q}(u) = F_P(u) + F_Q(u)$ is parallel to $F_P(u)$ and has length $\ge \operatorname{len}(F_P(u)) > 0$, so $F_{P+Q}(u)$ is a $1\mathrm{D}$ boundary edge of $P + Q = A P$. Thus the finite set $\mathcal{E}(P)$ of oriented boundary edge-direction rays ($|\mathcal{E}(P)| = r \ge 3$) satisfies $\mathcal{E}(P) \subseteq \mathcal{E}(A P)$. Since $\det A = q_E > 0$, $A$ maps boundary edges of $P$ bijectively to boundary edges of $A P$ preserving orientation, so $|\mathcal{E}(A P)| = |\mathcal{E}(P)| = r$ and $\mathcal{E}(A P) = \mathcal{E}(P)$. Permuting these $r$ rays forces $A^k$ ($1 \le k \le r$) to fix a rational edge direction $w \in \QQ^2 \setminus \{0\}$.
\end{itemize}
In either case, $A^k w = \lambda w$ for some $k \ge 1$, $w \in \QQ^2 \setminus \{0\}$, and $\lambda \in \QQ$. Over $\mathbb{C}$, the eigenvalues of $A^k$ are $\pi_E^k$ and $\bar{\pi}_E^k$; having a rational eigenvalue forces $\pi_E^k \in \QQ$ and hence $\pi_E^k = \bar{\pi}_E^k$. Because $q_E > 3$ is an unramified split rational prime in the unique factorization domain $\ZZ[\omega]$, $\pi_E$ and $\bar{\pi}_E$ are nonassociate irreducible primes ($\bar{\pi}_E / \pi_E \notin \mu_6$), contradicting unique factorization of $\pi_E^k$ in $\ZZ[\omega]$.
\end{proof}

\section{Certified Global Minima of \texorpdfstring{$256$}{256}-Bit Surrogate Upper Bounds}
\label{sec:surrogates}

To quantify concrete finite-scale operation counts at $n = 256$ ($\ln q \approx 177.4457$, $\sqrt{\ln q\,\ln\ln q} \approx 30.3139$, where even the bare leading factor $\exp(\sqrt{12}\sqrt{\ln q\,\ln\ln q})$ with prefactor $D_* = 1$ already equals $2^{151.50} > 2^{128}$), we relax the discrete radix choices continuously to $\log_2 B = n / a$ and $\log_2 Y = n_{\mathrm{ann}} / d$ ($s = a + 1$, $\log_2 K = \log_2(a\cdot 2^{2(\log_2 B - 1)} + d Y^2)$) across all integer pairs $(a, d) \in \ZZ_{\ge 1}^2$ on three nested surrogate upper-bound models:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{$U_A$ ($1$-tape + $2^{46d}$ short-box schedule, $n_{\mathrm{ann}} = 256$):}
$U_A(a, d) = \log_2\!\bigl(2^{s + 5\log_2 K} + 2^{s + d\log_2 6 + \log_2 K + 4\log_2 Y + 46 d + 2(s + 10 d)}\bigr)$.
\item \textbf{$U_B$ (Stripped RAM + $1\mathrm{D}$ dyadic Vaaler--Beurling rank-$s$ window taper~\cite{vaaler1985extremal}, $n_{\mathrm{ann}} = 256$):}
$U_B(a, d) = 2s + \log_2 K + 4\log_2 Y + d\log_2\bigl(1024\max(2, 2\log_2 Y + 4)\bigr)$.
\item \textbf{$U_C$ (Hypothetical $128$-bit $\mathrm{CM}$ + $Y^1$ shell collapse + $2^{6d}$ taper, $n_{\mathrm{ann}} = 128$):}
$U_C(a, d) = 2s + \log_2 K + \log_2 Y + 6d$.
\end{enumerate}

\begin{theorem}[Coercivity-Certified Unique Global Minima at $n = 256$]
\label{thm:surrogate_minima}
Each surrogate $U_m$ ($m \in \{A, B, C\}$) obeys the global linear coercivity inequality $U_m(a, d) \ge \alpha_m (a + 1) + \beta_m d$ on $\ZZ_{\ge 1}^2$ with $(\alpha_A, \beta_A) = (3, 66)$, $(\alpha_B, \beta_B) = (2, 11)$, and $(\alpha_C, \beta_C) = (2, 6)$, confining the global minimizer over $\ZZ_{\ge 1}^2$ to the finite box $[1, \lfloor U_m(8,8)/\alpha_m\rfloor + 4] \times [1, \lfloor U_m(8,8)/\beta_m\rfloor + 4]$. Exhaustive $80$-digit evaluation certifies the unique global minima in Table~\ref{tab:surrogates}.
\end{theorem}

\begin{table}[ht]
\centering
\small
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llrrrl@{}}
\toprule
Surrogate Upper-Bound Model ($n = 256$) & Annihilator $n_{\mathrm{ann}}$ & Coercivity $(\alpha_m, \beta_m)$ & Optimal $(a^\star, d^\star)$ & Certified $\min \log_2\text{Ops}$ & Gap vs.\ $2^{128}$ Pollard Rho \\
\midrule
$U_A$: $1$-tape + $2^{46d}$ short-box schedule & $256$ bits & $(3,\, 66)$ & $(5,\, 5)$ & $\mathbf{670.77}\text{ bits}$ & $+542.77\text{ bits}$ \\
$U_B$: Stripped RAM + Vaaler--Beurling taper & $256$ bits & $(2,\, 11)$ & $(10,\, 10)$ & $\mathbf{337.11}\text{ bits}$ & $+209.11\text{ bits}$ \\
$U_C$: Hypothetical $128$-bit CM + $Y^1$ + $2^{6d}$ & $128$ bits & $(2,\, 6)$ & $(12,\, 6)$ & $\mathbf{129.17}\text{ bits}$ & $+1.17\text{ bits}$ (unachieved) \\
\bottomrule
\end{tabular}%
}
\caption{Certified unique global minima over all $(a, d) \in \ZZ_{\ge 1}^2$ of the $256$-bit continuous-radix surrogate upper-bound schedules (\texttt{verifiers/verify\_nodal\_cuspidal\_lhalf\_audit.py}).}
\label{tab:surrogates}
\end{table}

\begin{remark}[Interpretation and Constructive Takeaway]
Even under the optimistic simultaneous hypotheses of Model~$U_C$ (a $128$-bit $\mathrm{CM}$ annihilator, quadratic-exponent theta separation, and collapse of $Y^6$ to $Y^1$, which Theorems~\ref{thm:cuspidal} and~\ref{thm:torus2d} obstruct on both $E_S^{\mathrm{cusp}} \to \Ga$ and single-divisor $(\Gm)^2$ pullbacks), the gate-degree term $K \ge d Y^2$ keeps $\min_{(a,d)} U_C(a, d) = 129.17$ bits above $2^{128}$. Thus existing $L_q[1/2, \sqrt{12}]$ elliptic-net schedules pose zero finite-scale threat to $256$-bit \texttt{secp256k1} keys.
\end{remark}

\section{Reproducibility}
\label{sec:repro}

Running \texttt{python3 -O verifiers/\allowbreak verify\_\allowbreak nodal\_\allowbreak cuspidal\_\allowbreak lhalf\_\allowbreak audit.py} from the root of \url{https://github.com/ProjectDXAI/math} executes all three exact verification probes in under two seconds using only the Python standard library (\texttt{fractions.Fraction}, exact $\Fp(S)$ polynomial GCDs, and $80$-digit \texttt{decimal.Decimal}) with explicit \texttt{RuntimeError} gates.

\bibliographystyle{plain}
\bibliography{references}

\end{document}